\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Identical Glauber populations and distinct quantum relaxation gaps: homogeneous and weak-link Ising chains},pdfauthor={Lin Tao}}
\newtheorem{theorem}{Theorem}
\newcommand{\sech}{\operatorname{sech}}
\title{Identical Glauber populations and distinct quantum relaxation gaps: homogeneous and weak-link Ising chains}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\\texttt{teller.lin@outlook.com}\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
Two local Lindblad lifts of the same open zero-field Ising heat-bath chain have identical population dynamics but different full relaxation gaps. For the homogeneous chain we obtain the exact classical Perron--Frobenius gap and identify a global-flip coherence controlling the coherent quantum gap at weak dephasing. With one weak bond an additional side-flip coherence has a decay rate quadratic in the bond strength, with a fourth-order remainder uniform in both segment lengths. One full mismatch-block decomposition and a length-uniform conservative comparison yield the exact competition of these branches in the stated weak-dephasing regime; the resolved lift remains uniformly gapped, even at the cut. This is a spectral comparison of distinct quantum generators, not two unravelings or a thermodynamic transition.
\end{abstract}

\section{Model and main result}
Classical heat-bath flip rates do not specify their extension to quantum coherences. A pattern-resolved local quantum embedding appears in Ref.~\cite{cubitt}; grouping those transitions into one coherent jump changes the off-diagonal dynamics. We first compare their complete gaps in the homogeneous chain, then determine how a single link tending to zero produces an additional parametrically slow eigenvalue. The central issue is uniformity in both side lengths, not merely a finite matrix expansion. Classical open-chain relaxation has been studied in Ref.~\cite{openchain}.

Consider an open path of $N=L+R\ge2$ sites, $L,R\ge1$. Fix $K>0$, $\gamma_0>0$, and $\epsilon_0>0$. For the homogeneous model take $J_j=K$ on every bond. For the weak-link model set $J_L=\epsilon\in[0,\epsilon_0]$ and $J_j=K$ for all other bonds $j,j+1$. In zero field the rates, Gibbs probability, and backward generator on spin configurations $x\in\{\pm1\}^N$ are
\begin{align}
 w_j(x)&=\frac{\gamma_0}{2}\left(1-x_j\tanh\sum_{k\sim j}J_{\min(j,k)}x_k\right),\\
 \pi_\epsilon(x)&=Z_\epsilon^{-1}\exp\left(\sum_{j=1}^{N-1}J_j x_jx_{j+1}\right),\\
 Q_\epsilon f(x)&=\sum_j w_j(x)\bigl(f(x^j)-f(x)\bigr).
\end{align}
Write $\pi,Q$ for the homogeneous Gibbs law and generator; the formulas with $\pi_\epsilon,Q_\epsilon$ also hold in that case by setting $\epsilon=K$, independently of the weak-link cap $\epsilon_0$. Here $x^j$ flips spin $j$, and only actual neighbors contribute. Set $B_j=\{j\}\cup\{k:k\sim j\}$, the closed neighborhood in the original path; we retain it also at $\epsilon=0$.

On $\mathcal H=(\mathbb C^2)^{\otimes N}$ write $X_j,Z_j$ for Pauli matrices, with $Z_j|x\rangle=x_j|x\rangle$. Let $P_{j,\alpha}$ project onto the full local input pattern $\alpha$ on $B_j$. The two models have no Hamiltonian, and their jump families are
\begin{align}
 L_j&=X_j\sqrt{w_j(Z)},&
 L_{j,\alpha}&=\sqrt{w_j(\alpha)}X_j P_{j,\alpha}.
\end{align}
The coherent lift sums $\mathcal D[L_j]$ over sites, the resolved lift sums $\mathcal D[L_{j,\alpha}]$ over sites and all actual local patterns, where $\mathcal D[A]\rho=A\rho A^\dagger-\{A^\dagger A,\rho\}/2$. Both include $\sum_j m\mathcal D[Z_j]$ with $m\ge0$ (the homogeneous dephasing parameter is also denoted $\gamma_m=m$). All jumps have support on the actual closed neighborhoods, two sites at the ends and three in the interior. The identity $L_j=\sum_\alpha L_{j,\alpha}$ does not make these the same generator: the coherent sum retains cross-pattern recycling. Our resolved convention retains the neighborhood even at a zero bond.

For the weak-link model define the fixed positive constants
\begin{equation}
 A_* =\max(K,\epsilon_0),\qquad
 \delta_* =\gamma_0(1-\tanh(2A_*)),\qquad
 c_*=\frac{\gamma_0K^2}{8}\sech^4(2A_*).
 \label{eq:constants}
\end{equation}
For either side $s=L,R$ write $t_s=\tanh K$ if its length exceeds one, and $t_s=0$ for a singleton. A spectral gap for a unique-state relaxing generator is the smallest nonzero decay rate $-\operatorname{Re}\zeta$ of its spectrum; at a nonunique stationary endpoint we instead specify the kernel.

For the homogeneous model put $t_1=\tanh K$, $t_2=\tanh(2K)=2t_1/(1+t_1^2)$, and
\[
 \delta_c=\gamma_0(1-t_2)>0,\qquad c_K=\gamma_0t_2^2/32>0.
\]
Write $\Pi=\operatorname{diag}\pi$ for the appropriate Gibbs density and $U_{\rm all}=\prod_j X_j$.

\begin{theorem}[Homogeneous chain]\label{thm:hom}
The two lifts have identical autonomous classical population evolution at all times and for arbitrary initial coherences. The full classical gap in the homogeneous model is
\begin{equation}\label{eq:classgap}
 \delta_N=\gamma_0-\rho(C)\ge\delta_c,
\end{equation}
where $C$ is the nonnegative $N$-by-$N$ matrix whose row entries for neighbors are $\gamma_0t_2/2$ at interior sites, $\gamma_0t_1$ at endpoints, and zero otherwise; $\rho(C)$ is its Perron eigenvalue. Both quantum spectra are real and diagonalizable. For $m>0$ the coherent lift has a unique faithful stationary density and its full gap is exactly
\begin{equation}\label{eq:weakgap}
 \Delta_{\rm coh}=2Nm\quad\text{if}\quad 0<2Nm\le\min\{\delta_c,c_K\}.
\end{equation} At $m=0$ its stationary operator kernel is exactly $\operatorname{span}\{\Pi,\Pi U_{\rm all}\}$. The resolved lift is primitive for all $m\ge0$, and
\begin{equation}\label{eq:resgap}
 \Delta_{\rm res}\ge\min\{\delta_N,\delta_c+2m\}\ge\delta_c.
\end{equation}
The stationary density in both primitive cases is the diagonal Gibbs state.
\end{theorem}

\begin{theorem}[Weak-link chain]\label{thm:main}
In the weak-link model the two population laws are precisely $Q_\epsilon^T$, including arbitrary initial coherences. The full classical gap $\delta_{\rm cl}$ is at least $\delta_*$ and the resolved quantum gap is at least $\min(\delta_{\rm cl},\delta_*+2m)\ge\delta_*$, uniformly in both lengths and the weak bond.

For the coherent embedding, all mismatch blocks have real diagonalizable spectra. The all-spin-flip block is $Q_\epsilon^T-2NmI$. The two whole-side-flip blocks have largest eigenvalues $-\lambda(\epsilon)-2mL$ and $-\lambda(\epsilon)-2mR$, with
\begin{equation}
 \lambda(0)=0,\quad\lambda(\epsilon)>0\ (\epsilon>0),\qquad
 \lambda(\epsilon)=\frac{\gamma_0}{4}
 \big[(1-t_L^4)+(1-t_R^4)\big]\epsilon^2+O(\epsilon^4).
 \label{eq:quad}
\end{equation}
The error constant and small-$\epsilon$ interval are uniform in both lengths. Every other nonempty proper mismatch block has eigenvalues at most $-c_*-2m|D|$. For $m>0$ the coherent dynamics have a unique faithful stationary state, and whenever $0<2Nm\le\min(\delta_*,c_*)$ their full gap is exactly
\begin{equation}
 \boxed{\Delta_{\rm coh}=
 \min\{2Nm,\lambda(\epsilon)+2m\min(L,R)\}.}
 \label{eq:min}
\end{equation}
At $m=0$ the stationary operator kernel has dimension two for $\epsilon>0$ and four for $\epsilon=0$. The resolved dynamics are primitive for all specified $m,\epsilon$, including the cut.
\end{theorem}

The weak-link branch is a quantum coherence eigenvalue even though the classical population dynamics retain their uniform gap. The formula \eqref{eq:min} describes its competition with the global coherence in the stated regime. We do not assert that this minimum remains the full gap at arbitrary dephasing. At fixed $N,K,\gamma_0$ the ratio between the resolved and homogeneous coherent gaps diverges as $m\downarrow0$; no thermodynamic limit is required.

\section{Classical gap: shared coupling and the homogeneous exact value}
Each rate is between $\delta_*/2$ and $\gamma_0$ in the weak-link model (between $\delta_c/2$ and $\gamma_0$ in the homogeneous model). The ratio of forward and reverse rates satisfies
\[
 \frac{w_j(x)}{w_j(x^j)}
 =\exp\left(-2x_j\sum_{k\sim j}J_{\min(j,k)}x_k\right)
 =\frac{\pi_\epsilon(x^j)}{\pi_\epsilon(x)}.
\]
Detailed balance gives the self-adjoint operator $Q_\epsilon$ on $\ell^2(\pi_\epsilon)$, with Dirichlet form
\[
 -\langle f,Q_\epsilon f\rangle_{\pi_\epsilon}
 =\frac12\sum_{x,j}\pi_\epsilon(x)w_j(x)|f(x^j)-f(x)|^2.
\]
The hypercube of positive configuration flips stays connected even when the spatial bond is zero; hence the stationary zero is simple.

At an interior site the hyperbolic tangent is exactly $a_j x_{j-1}+b_j x_{j+1}$, where
\[
 a_j=\frac{\tanh(J_{j-1}+J_j)+\tanh(J_{j-1}-J_j)}{2},\qquad
 b_j=\frac{\tanh(J_{j-1}+J_j)-\tanh(J_{j-1}-J_j)}{2}.
\]
Both coefficients are nonnegative, and their sum is $\tanh(J_{j-1}+J_j)$. The boundary analog is $\tanh J$ times the single neighbor. Thus the exact coordinate drift reads $Q_\epsilon x_j=-\gamma_0 x_j+\sum_k C_{jk}x_k$, with a nonnegative matrix $C$ of row sums at most $\gamma_0-\delta_*$. We need a bound for the full generator rather than just this closed spin subspace.

Couple every start by a common Poisson clock of rate $\gamma_0$ at each site and a common uniform number giving the reset to plus with probability $(1+\tanh\sum Jx_k)/2$, else minus. This reproduces $w_j$ exactly. Nonnegative couplings make these resets monotone, so the trajectories from the all-minus and all-plus configurations bound every other coupled start. Let $d_j(t)$ be their expected spin difference. Then $d'=(-\gamma_0I+C)d$, $d(0)=2\mathbf1$. The matrix exponential is nonnegative and $(-\gamma_0I+C)\mathbf1\le-\delta_*\mathbf1$. Comparison with the scalar solution gives $d(t)\le2e^{-\delta_*t}\mathbf1$ (integrate the nonnegative forcing difference against the positive semigroup).

If two bounding trajectories disagree at some site, their total spin difference is at least two. Their disagreement probability is therefore at most $Ne^{-\delta_*t}$. For arbitrary starts $x,y$ and a bounded real function $f$,
\[
 |(e^{tQ_\epsilon}f)(x)-(e^{tQ_\epsilon}f)(y)|
 \le2N\|f\|_\infty e^{-\delta_*t}.
\]
Applying this estimate to any nonconstant eigenfunction at fixed finite $N$, with $x,y$ where its values differ, and letting $t\to\infty$ gives its decay rate at least $\delta_*$. Reversibility ensures all eigenvalues are real. This proves the full classical Poincar\'e bound independent of $N$. At $\epsilon=0$ the Gibbs law $\pi_0$ is the product of the two open-side laws, and the same estimate holds for the cut chain, including singleton sides.

\paragraph{Exact homogeneous gap.}
For homogeneous couplings the interior hyperbolic tangent is $t_2(x_{j-1}+x_{j+1})/2$, and at an endpoint it is $t_1$ times its neighbor. Hence the drift matrix $C$ has the entries of Theorem~\ref{thm:hom}. It is irreducible for $N\ge2,K>0$. By Perron--Frobenius there is a positive left eigenvector $v$ with $v^TC=r_Cv^T$, $r_C=\rho(C)\le\gamma_0t_2$ by the row-sum bound. Therefore $v^Tx$ is a nonconstant eigenfunction of the full backward generator with eigenvalue $-\delta_N$. This gives a classical gap upper bound, not yet exclusion of slower modes. Use the same bounding trajectories as above but the weighted disagreement:
\[
 \tfrac12v^Td(t)=e^{-\delta_Nt}\sum_j v_j .
\]
If the extremes disagree, this weighted disagreement is at least $\min_jv_j$ before expectation. Thus the analogue of the coupling bound for any two starts $x,y$ is
\[
 |(e^{tQ}f)(x)-(e^{tQ}f)(y)|
 \le2\|f\|_\infty\frac{\sum_jv_j}{\min_jv_j}e^{-\delta_Nt}.
\]
For any nonconstant eigenfunction, take starts of unequal values and let $t\to\infty$ at fixed finite $N$. Its decay rate cannot be below $\delta_N$. Together with detailed balance and the spin eigenfunction this proves \eqref{eq:classgap} for the entire generator. The prefactor need not be length-uniform; the exponent bound is uniform. For $N=2$ both sites are endpoints and $\delta_2=\gamma_0(1-t_1)$.

\section{Complete quantum mismatch blocks}
For each $D\subseteq\{1,\ldots,N\}$ let $x^D$ flip precisely those sites. The matrix units $E_{x,x^D}=|x\rangle\langle x^D|$ span a block of dimension $2^N$; the $2^N$ blocks partition the full operator space. Write $y=x^D$. Coherent recycling at $j$ sends $E_{x,y}$ to $E_{x^j,y^j}$ with amplitude
\[
 p_j^D(x)=\sqrt{w_j(x)w_j(y)}.
\]
In the resolved model its amplitude is multiplied by $\mathbf1_{D\cap B_j=\varnothing}$, since the same local input pattern must occur on both legs. Both losses equal $-[w_j(x)+w_j(y)]/2$, as their sums of jump effects coincide. The common dephasing contributes $-2m|D|$ to the entire block. Simultaneous flips preserve $D$, and the empty block is precisely the classical forward generator, without inputs from other blocks. This yields identical populations for all times and initial density matrices.

Let $M_D$ denote the block in forward (column) orientation and set $r_D(x)=\sqrt{\pi_\epsilon(x)\pi_\epsilon(x^D)}$. Multiplying the two detailed-balance identities and taking square roots yields
\[
 r_D(x)p_j^D(x)=r_D(x^j)p_j^D(x^j).
\]
The identity is unchanged by the resolved indicator. With $R_D=\operatorname{diag}(r_D)$, hence $M_DR_D=R_DM_D^T$, the similar matrix $R_D^{-1/2}M_DR_D^{1/2}$ is symmetric. The spectrum is real and diagonalizable. Since off-diagonal entries are nonnegative, a lower bound on negative column sums implies an upper spectral bound by applying Gershgorin to $M_D^T$.

The exact coherent kill at $x$ is
\begin{equation}
 k_D(x)+2m|D|,\qquad
 k_D(x)=\frac12\sum_j(\sqrt{w_j(x)}-\sqrt{w_j(x^D)})^2.
 \label{eq:kill}
\end{equation}
For the resolved lift, the allowed recycling cancels its corresponding loss exactly. For every nonempty $D$, a site in $D$ and one actual path neighbor have neighborhoods intersecting $D$ and consequently each loses at least $\delta_*/2$ from missing recycling (or $\delta_c/2$ in the homogeneous model). This uses the held-fixed neighborhoods even at the zero link. All nonempty resolved blocks therefore have spectrum at most $-\delta_*-2m|D|$ in the weak-link model and $-\delta_c-2m|D|$ in the homogeneous model, proving both resolved gap bounds and uniqueness of the faithful stationary Gibbs density. Since each block is diagonalizable with the only stationary eigenvalue simple, the state converges uniformly at fixed finite $N$ to that faithful density; in particular the semigroup is positivity improving for sufficiently large time.

\subsection{Strong-edge witness and exact all-flip branch}
A crossed edge is an edge with one endpoint in $D$, the other outside. If $D$ is nonempty and proper, at least one edge crosses. The crossed-edge subgraph of a path consists of paths and isolated vertices; a nonempty component has an endpoint with exactly one crossed incident edge (also for an alternating $D$). At that site the signed bond product changes sign on exactly one edge, so there is no cancellation between two changed fields.

In the homogeneous model the absolute rate difference at a witness site is $\gamma_0t_2/2$ at an interior site or $\gamma_0t_1\ge\gamma_0t_2/2$ at an endpoint. This holds for every $x$ and also when $N=2$. Using $w,w'\le\gamma_0$, the witness contribution to \eqref{eq:kill} is
\[
 \frac12(\sqrt w-\sqrt{w'})^2
 =\frac{(w-w')^2}{2(\sqrt w+\sqrt{w'})^2}
 \ge\frac{(w-w')^2}{8\gamma_0}\ge c_K .
\]
The other terms are nonnegative. Every nonempty proper homogeneous mismatch block has spectrum at most $-c_K-2m|D|$.

In the weak-link case, if $D$ is nonempty, proper and not either whole side of the weak bond, at least one strong edge crosses. Choose a crossed-edge path component containing a strong edge. If it has one edge, that edge is strong. Otherwise its two end edges cannot both be the unique weak edge, so at least one of its endpoints is a witness incident to exactly one crossed, strong edge. The signed fields there differ by $2K$ and remain in $[-2A_*,2A_*]$. The mean-value theorem for $\tanh$ gives a rate difference at least $\gamma_0K\sech^2(2A_*)$. The same square-root inequality gives kill at least $c_*$. This proves the stated proper non-side bound; it is vacuous for $N=2$.

For the all-flip set, $w_j(-x)=w_j(x)$ even at the weak link. Recycling and anticommutator are exactly classical, so the block is $Q_\epsilon^T-2NmI$, with maximal eigenvalue $-2Nm$ and eigenoperator $\Pi_\epsilon U_{\rm all}$, where $\Pi_\epsilon=\operatorname{diag}\pi_\epsilon$ and $U_{\rm all}=\prod_jX_j$. This exact all-flip branch is not an isolated aligned matrix unit but a Gibbs-weighted coherence over every configuration. In the homogeneous case it immediately gives the exact weak-dephasing gap: every proper nonempty block decays at least $c_K$, the nonzero diagonal spectrum at least $\delta_N\ge\delta_c$, and the all-flip maximum is $-2Nm$. Under \eqref{eq:weakgap} the latter is the slowest decay. At $m=0$ only the empty and all-flip blocks have stationary modes, one each, and $\Pi(I\pm U_{\rm all})$ are distinct stationary states (positive since $\Pi$ commutes with $U_{\rm all}$ and trace one since the flip has zero diagonal). At positive dephasing the coherent lift is primitive regardless of the weak-regime inequality, by the negative nonempty block bounds. This completes the homogeneous proof. For the weak-link model only the two partial-side mismatch blocks remain to be controlled.

\section{The weak-link branch and its length-uniform coefficient}
Define $S_L=\{1,\ldots,L\}$ and $S_R=S_L^c$. For $D=S_L$ the weak bond product alone changes sign under the side flip. Thus
\[
 r_D(x)=Z_\epsilon^{-1}\exp\left(K\sum_{j\ne L}x_jx_{j+1}\right).
\]
After normalization this is exactly $\pi_0$, without approximation. Global flip invariance also gives $w_j(x^{S_R})=w_j(x^{S_L})$, so the two unshifted side blocks are identical as matrices and dephasing merely shifts by $-2mL$ and $-2mR$.

Only the two interface sites contribute to $k=k_{S_L}$. At such a site let $u=\tanh(Kx_jx_{\rm inner})$ if the side has at least two sites, or $u=0$ if it is a singleton. Put $b=x_Lx_{L+1}$, $q=\tanh\epsilon$ and $w_0=\gamma_0(1-u)/2$. The signed local fields differ only in the weak contribution, so the two exact interface rates satisfy
\begin{equation}
 w_+=w_0\frac{1-bq}{1+ubq},\qquad
 w_-=w_0\frac{1+bq}{1-ubq}.
 \label{eq:wpm}
\end{equation}
Their arithmetic and geometric means are respectively
\[
 \overline w=w_0\frac{1+u q^2}{1-u^2q^2},\qquad
 w_g=w_0\sqrt{\frac{1-q^2}{1-u^2q^2}}.
\]
Both are exactly even in $\epsilon$, independent of $b$. The interface kill is their difference. Expanding at zero (or differentiating the root difference in \eqref{eq:wpm}) gives
\begin{equation}
 k_j=\frac{\gamma_0}{4}(1-u)(1+u)^2\epsilon^2+O(\epsilon^4).
 \label{eq:kcoeff}
\end{equation}
The cubic term vanishes by the exact evenness. The constants are fixed independently of length because $u$ ranges over three possible fixed values, $0,\pm\tanh K$, and the rates stay positive. Thus $\|k\|_\infty\le C\epsilon^2$. For every positive $\epsilon$ the two signed weak fields differ and both interface kills are strictly positive.

The Gibbs law on an open side factors in the variables consisting of its first spin and the consecutive bond products: the map to those variables is bijective and each bond product $s$ has probability $(1+s t_s)/2$. For a nonsingleton side this gives $\mathbb E u=t_s^2$, $\mathbb E u^2=t_s^2$ and $\mathbb E u^3=t_s^4$; the same identities hold at a singleton with $u=t_s=0$. Using $(1-u)(1+u)^2=1+u-u^2-u^3$,
\begin{equation}
 \mu(\epsilon):=\mathbb E_{\pi_0} k
 =\frac{\gamma_0}{4}[(1-t_L^4)+(1-t_R^4)]\epsilon^2+O(\epsilon^4).
 \label{eq:mu}
\end{equation}
The coefficient is positive uniformly in the two lengths. The estimate \eqref{eq:mu} alone is only a scalar Rayleigh upper bound; a uniform spectral argument is essential.

\subsection{Uniform conservative comparison and Schur elimination}
Let $Q_g$ be the backward conservative generator with rates $p_j^{S_L}$. Its normalized reversible measure is $\pi_0$, by the preceding detailed-balance calculation. Away from the interface its rates equal the cut rates. At either interface,
\[
 \frac{p_j^{S_L}(x)}{w_j(x;0)}
 =\sqrt{\frac{1-q^2}{1-u^2q^2}}
 \ge\sech(\epsilon_0).
\]
Comparison of the two reversible Dirichlet forms in the same weighted space gives, for $f\perp1$,
\begin{equation}
 \langle f,-Q_g f\rangle_{\pi_0}
 \ge g\|f\|_{\pi_0}^2,\qquad g=\sech(\epsilon_0)\delta_*>0 .
 \label{eq:g}
\end{equation}
This lower reference gap is uniform; no bound on the norm of the extensive full generator difference is required.

The unshifted side block is $Q_g^T-\operatorname{diag}k$. The spectrum of its negative is the spectrum of the self-adjoint positive operator $H_\epsilon=-Q_g+k$ on $\ell^2(\pi_0)$, and its smallest eigenvalue is $\lambda(\epsilon)$. The normalized constant vector gives $0\le\lambda\le\mu$. With $P=|1\rangle\langle1|$ and $E=I-P$, put $v=Ek1$, $A=EH_\epsilon E$ restricted to the orthogonal complement. Then
\[
 H_\epsilon=\begin{pmatrix}\mu&v^\dagger\\v&A\end{pmatrix},
 \qquad A\ge gI,\qquad \|v\|^2=\operatorname{Var}_{\pi_0}(k).
\]
Choose $\epsilon_1>0$ uniformly in $L,R$ such that $\mu\le g/2$ for $\epsilon\le\epsilon_1$. A ground eigenvector $z1+h$ must have $z\ne0$ because otherwise its Rayleigh quotient is at least $g$. Eliminating $h=-z(A-\lambda)^{-1}v$ in the upper equation yields
\begin{equation}
 \lambda=\mu-\langle v,(A-\lambda)^{-1}v\rangle,\qquad
 0\le\mu-\lambda\le\frac{\operatorname{Var}_{\pi_0}k}{g-\mu}.
 \label{eq:schur}
\end{equation}
Since $\|k\|_\infty=O(\epsilon^2)$, the difference is $O(\epsilon^4)$ uniformly by \eqref{eq:g}. Combining with \eqref{eq:mu} proves \eqref{eq:quad}. The error can be bounded by a larger fixed constant times $\epsilon^4$ on the entire compact interval, since only two sites contribute to the uniformly bounded $k$ and $\epsilon\ge\epsilon_1$ elsewhere. At zero the kill vanishes and $\lambda=0$. For each positive $\epsilon$ the pointwise positive kill gives $\lambda>0$. The unshifted side blocks have simple maximum eigenvalues by irreducible Metzler Perron--Frobenius, since all geometric rates are positive. Uniformity of \eqref{eq:schur} avoids any exchange of perturbative and large-size limits.

\section{Full minimum, endpoint kernels, and exact checks}
For $m>0$ every nonempty coherent block has strictly negative spectrum by the results above, while the diagonal zero is simple. Thus the stationary density is the faithful Gibbs density and the dynamics relax to it, with positivity improvement for sufficiently large time as in the homogeneous case. Under the weak-dephasing condition of Theorem~\ref{thm:main}, all other nonzero classical and proper non-side eigenvalues lie below or at $-2Nm$. The all-flip block realizes $-2Nm$; the two side blocks realize their maxima $-\lambda-2mL$ and $-\lambda-2mR$. This proves \eqref{eq:min} without discarded spectral sectors.

At $m=0$, $\epsilon>0$, the empty and all-flip blocks each have a simple zero, and the remaining blocks are strictly negative. At the cut each side block additionally has zero kill and becomes the cut classical forward generator. Thus the kernel at the cut is exactly
\[
 \operatorname{span}\{\Pi_0,\Pi_0 U_L,\Pi_0 U_R,\Pi_0 U_LU_R\},
 \qquad U_s=\prod_{j\in S_s}X_j .
\]
These operators are independent because they reside in distinct mismatch blocks. Since both side flips commute with $\Pi_0$, the four states $\Pi_0(I\pm U_L)(I\pm U_R)$ are positive and trace one; every nonidentity flip product has zero trace. They are distinct. The connected zero-dephasing endpoint instead has exactly $\operatorname{span}\{\Pi_\epsilon,\Pi_\epsilon U_{\rm all}\}$, with the corresponding two states $\Pi_\epsilon(I\pm U_{\rm all})$. Excluding all stationary eigenvalues and reporting the next nonzero decay rate is a different convention from the unique-state gap used in \eqref{eq:min}. This completes the proof.

\subsection{Homogeneous checks}

For $N=2$, set $t_1=3/5$, $\gamma_0=1$. Then $t_2=15/17$, $\delta_c=2/17$, $c_K=225/9248$, $\delta_2=2/5$. The actual rate at either site is $1/5$ if the spins are aligned and $4/5$ otherwise. Building the actual Hilbert-space jumps and their entire $16$-by-$16$ Liouville matrices gives the spectra at $m=0$ below (parentheses denote multiplicities).
\begin{center}
\small
\begin{tabular}{ll}
Coherent & $-2(2),-9/5(2),-8/5(2),-1(4),-2/5(2),-1/5(2),0(2)$\\
Resolved & $-2(1),-8/5(3),-1(8),-2/5(3),0(1)$
\end{tabular}
\end{center}
At $m=1/200$, condition \eqref{eq:weakgap} holds, so the coherent gap is exactly $1/50$. For the resolved lift at $N=2$, every nonempty mismatch suppresses both recycling sites (both closed neighborhoods are the entire path). Using the minimum actual rate $1/5$ gives at least $2/5$ loss before dephasing; the diagonal gap $2/5$ is present. Thus $\Delta_{\rm res}=2/5$ exactly for this example.

A distinct exact check uses $N=3$, $t_1=1/3$, $\gamma_0=1$, $m=1/1000$. Endpoint rates are $1/3,2/3$; internal rates are $1/5,1/2,4/5$. The diagonal block of each independently constructed full $64$-by-$64$ Liouville matrix has the characteristic polynomial
\[
 p(x)=\frac{x(x+1)(x+2)(x+3)(5x^2+10x+4)(5x^2+20x+19)}{25}.
\]
Its full classical gap is $1-1/\sqrt5$, also given by \eqref{eq:classgap}. The all-mismatch coherent block polynomial is exactly $p(x+3/500)$, in agreement with the all-flip shift. With $\delta_c=2/5$, $c_K=9/800$ and $2Nm=3/500$, the exact coherent gap is $3/500$, whereas the resolved gap has the lower bound $2/5$. The bundled deterministic exact diagnostics construct the full matrices, check the block identities and stationary modes, and reproduce these polynomials and spectra; the analytic proof, not finite-size extrapolation, supplies the uniform statements.

\subsection{Weak-link checks}
For two singleton sides ($N=2$), the geometric rates are $\gamma_0\sech(\epsilon)/2$ and both kills are constant. Hence $\lambda=\gamma_0(1-\sech\epsilon)$ exactly, with coefficient $\gamma_0/2$. As checks at $\gamma_0=1$, $\tanh K=3/5$, the exact coefficients are $1169/2500$ for one singleton and one nonsingleton side and $272/625$ when both sides are nonsingletons. At $\tanh K=1/3$ the one-singleton coefficient is $161/324$. The source archive includes exact arithmetic diagnostics of the full $16$, $64$, and $256$ dimensional superoperators at several actual sizes and cuts, and a distinct $64$-dimensional direct jump-matrix calculation. They check the mismatch decomposition, identical diagonal block, complementary side shifts, actual rates, cut/noncut kernel counts in the independent case, and the coefficient. These are supplementary checks, not extrapolations used in the analytic proof.

\section{Relation to prior work and scope}
Glauber dynamics are classical spin relaxation \cite{glauber}. Classical disordered stochastic Ising spectra are already studied, e.g. Ref.~\cite{gianfelice}; here a single weak ferromagnetic bond does not close the proven uniform classical gap. The resolved local quantum embedding and its matrix-unit action are known \cite[Def.~7.3, Eqs.~(42)--(45)]{cubitt}. Their local-projector dephasing convention produces a coefficient $-\gamma d_H$, while our single $\sqrt m Z_j$ jump gives $-2m d_H$. Strong and weak symmetry distinctions in Lindbladian dynamics and their stationary spaces are also established \cite{buca,lieu}. In our coherent zero-dephasing model the globally flipped Gibbs mode reflects a strong symmetry: $U_{\rm all}$ commutes with every coherent jump, but permutes the resolved jumps. Both generators are covariant under the global flip while positive dephasing removes the coherent strong symmetry. At the cut and zero dephasing both side flips become strong symmetries independently. What is quantified here is the additional partial-flip mode arising near that cut and the full gap competition under dephasing. We use the full block representation, not a spin-drift spectral proxy. The two regimes are proved here in a shared model and use the same physical coherence blocks; no external self-citation is required.

The crossed-edge path argument need not extend to a cycle, where a crossed-edge component can have no endpoints. No claim is made about random spatial disorder, periodic chains, thermodynamic or critical scaling, a Hamiltonian, non-Markovian memory, feedback, dissipative time crystals, measurement-induced transitions, or hardware. The constants are uniform at fixed bounded coupling on the stipulated finite path. We do not assert a new general symmetry or embedding principle.

\paragraph{AI assistance and data.} This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research and manuscript preparation. The clean source contains four unmodified exact diagnostics and outputs; original research records and predecessors are retained separately as private evidence. No experimental data are required.

\end{document}